\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,fancyhdr,booktabs}
\usepackage[colorlinks=true]{hyperref}
\definecolor{ink}{RGB}{23,53,77}
\definecolor{accent}{RGB}{0,95,98}
\hypersetup{linkcolor=accent,urlcolor=accent,citecolor=accent,
pdftitle={A sharp spectral sharing law for a qubit reference},
pdfauthor={John Tripodo}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\Op}[1]{|#1\rangle\langle#1|}
\newcommand{\E}[1]{\langle #1\rangle}
\newcommand{\secname}[1]{\par\smallskip\noindent\textbf{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}A sharp spectral sharing law\\[4pt]for a qubit reference\par}
\medskip
{\large\href{https://orcid.org/0009-0006-9180-4953}{John Tripodo}}\\[3pt]
{\small December 2026}
\end{center}
\begin{abstract}
For a maximally mixed qubit and any finite family of finite-dimensional receivers, the largest eigenvalues of the qubit--receiver marginals have total positive excess over $1/2$ at most $1/2$. Every allocation occurs if each receiver has dimension at least two. Equivalently, for a rank-two projection the operator norms of its single-site partial traces sum to at most the number of sites plus one. This settles a second Ky Fan inequality for spin alignment with independent complementary states. The proof pairs each maximizing eigenvector with its spin flip. We classify equality and determine the attainable largest eigenvalues at every reference bias, as well as the full region of ordinary pair negativities for qubit receivers.
\end{abstract}

\section{How much can the pairs share?}
A qubit $R$ in a Bell pair with $B_1$ gives $\lambda_{\max}(\rho_{RB_1})=1$.
Every other receiver is then independent of $R$, and its pair has largest eigenvalue at most $1/2$. Can many small gains above $1/2$ add up to more than the gain from a single Bell pair?

\begin{theorem}[Spectral sharing]\label{thm:main}
Let $\rho$ be a density operator on $R B_1\cdots B_n$, where $n\ge1$, $\dim R=2$, $\rho_R=I/2$ and all systems are finite dimensional. Write $q_i=\lambda_{\max}(\rho_{RB_i})$ and $x_+=\max\{x,0\}$. Then
\begin{equation}\label{eq:main}
 \boxed{\displaystyle\sum_i(2q_i-1)_+\le1}
 \qquad\text{and hence}\qquad 2\sum_i q_i\le n+1.
\end{equation}
If each receiver has dimension at least two, the vectors $((2q_i-1)_+)_i$ fill the entire simplex $\{w\ge0:\sum_i w_i\le1\}$.
\end{theorem}

\secname{Sharpness.}
Add a spectator qubit indexed by zero. Set $w_0=1-\sum_{i=1}^n w_i$ and let $e_j$ denote the word with a single one at position $j$. Use the pure state
\[
 2^{-1/2}\bigg(\ket1\ket{0^{n+1}}-\ket0\sum_{j=0}^n\sqrt{w_j}\ket{e_j}\bigg).
\]
The terms with all bits outside $RB_i$ zero give a rank-one block of trace $(1+w_i)/2$ on $RB_i$. The other terms contribute $(1-w_i)/2$ on the orthogonal word $00$. Trace out the spectator. For four receivers, $w_i=1/4$ gives $q_i=5/8$ at each site, so the sharp total is $5/2$. On the face $\sum_iw_i=1$ no spectator is needed.

\secname{Relation to spin alignment.}
Alhejji and Knill~\cite[Sec.~V]{ak} proposed maximizing sums of convex spectral functions of marginals subject to a global spectral constraint. They proved classical optimality when the retained sets form a partition. Here the retained sets omit one site each, so they overlap as soon as $n\ge3$. We solve this case for a flat rank-two spectrum and weighted largest eigenvalues. By the variational principle this also bounds the sum of the two largest eigenvalues of $\sum_i I_i\otimes\omega_i$, where the complementary states $\omega_i$ may be chosen independently. The analogous third-sum inequality already fails on three qubits~\cite{sc,akp}.

\secname{Proof idea.}
At a maximum, fix the actual top rays of the pairs. A common first variation then gives an operator annihilating the state. Multiplying by the spin-flipped rays turns all two-site terms into positive operators. The top-eigenvector equations determine the sign of the one-site terms. Section~\ref{sec:proof} contains the whole upper-bound argument. Sections~\ref{sec:erase}--\ref{sec:neg} derive its consequences. The equality classification is independent of these applications and appears in Appendix~\ref{sec:eq}.

\section{Proof of the sharing law}\label{sec:proof}
All local operators are extended by identities on unmentioned factors. Marginals use the ordinary partial trace. We write $\Tr$ of a local matrix on its own space unless the argument contains a global state.

\secname{Reduction to qubits.}
Trace out receivers with $q_i\le1/2$. For an active receiver ($q_i>1/2$), let $P_i=\Op{p_i}$ project onto a unit top eigenvector and $N_i=\Tr_{B_i}P_i$. Since $\rho_{RB_i}\succeq q_i P_i$, we have $q_iN_i\preceq I/2$. Thus $N_i$ is invertible, and the ray has Schmidt rank two. Its eigenvalue is simple because the pair has trace one.

Identify its receiver Schmidt support with a qubit. Apply the channel which retains this block, deletes cross terms and sends the remaining block to its trace times $I/2$. This preserves the reference and all other pair states. If $L_i$ is the unnormalized reference marginal of the remaining block, the chosen ray gains $\Tr(N_iL_i)/2\ge0$. We may therefore work with qubits. At equality this gain must vanish at every active receiver. Since $N_i>0$, the discarded mass is zero, and positivity forces the cross terms to vanish too.

\secname{Choosing a maximum.}
Maximize the left side of~\eqref{eq:main} on the compact set of qubit states with reference $I/2$. Its maximum is at least one by the example above. Trace out all inactive receivers at a maximizer and label the rest $1,\ldots,m$. The reduced state still maximizes the objective on these $m$ sites, since any trial state can be extended by appending pure unused receivers. Choose $p_i,P_i,N_i$ at this maximum. Put
\[
 D=2\rho,\quad D_i=2\rho_{RB_i},\quad r_i=2q_i,\quad
 t_i=r_i-1>0,\quad \tau=\sum_i t_i\ge1.
\]
Thus $D_R=I$. Define the following reference and pair operators,
\[
 M=\sum_i t_iN_i,\qquad T_i=N_i-P_i,\qquad
 Q=M+\sum_i T_i=\sum_i(r_iN_i-P_i).
\]
In particular $M>0$ and $\Tr M=\tau$. Every feasible $D'\succeq0$ with $D'_R=I$ satisfies
\[
 \Tr(D'Q)=\sum_i(r_i-\bra{p_i}D'_i\ket{p_i})
 \ge\sum_i(r_i-\lambda_{\max}(D'_i))\ge0,
\]
since the sum of untruncated excesses is bounded by the maximum of their positive parts. Equality holds at $D$.

\begin{lemma}[Stationarity]\label{lem:stat}
The maximizing state satisfies $QD=0$.
\end{lemma}
\begin{proof}
The reference marginal of $QD$ is zero term by term, since
$r_iN_i D_R-\Tr_{B_i}(P_iD_i)=0$. The same holds for $DQ$.
Set $B=QDQ$ and use the Pauli matrices $X,Y,Z$ on $R$. For real $s$ put
\[
 D_s=(I-sQ)D(I-sQ)+s^2\sum_{V\in\{X,Y,Z\}} V_R B V_R^*.
\]
This is positive semidefinite. Its reference marginal is $(1+2s^2\Tr B)I$ by the identity $A+XAX+YAY+ZAZ=2(\Tr A)I$ for $2\times2$ matrices. Rescaling therefore gives a feasible state. The polynomial $\Tr(D_s Q)$ is nonnegative for both signs of $s$ and vanishes at zero. Its linear coefficient $-2\Tr B$ vanishes. As $B=(QD^{1/2})(QD^{1/2})^*$, this proves the lemma.
\end{proof}

\secname{The second ray.}
Identify a two-qubit vector with its coefficient matrix, reference index first. Define its spin flip $u$ and scalar $k$ by
\[
 p=\begin{pmatrix}a&b\\c&d\end{pmatrix},\qquad
 u=\begin{pmatrix}\bar d&-\bar c\\-\bar b&\bar a\end{pmatrix},\qquad k=\overline{ad-bc}.
\]
The matrix products $up^*=p^*u=kI$ give, with $N=pp^*$ and $X$ acting on the reference,
\[
 Nu=kp,\qquad \bra p X\ket u=k\Tr X .
\]
Return to vector notation and set $U=\Op u$. Then $UN=\bar k\ket u\bra p$, $UP=2UN$ and $UT=-UN$. At every active site $k_i\ne0$ by full Schmidt rank.

\begin{lemma}[Two sites]\label{lem:pair}
Write $u_i=\ket0 b_i-\ket1 a_i$ with receiver columns $a_i,b_i$. For $i\ne j$,
\[
 U_iT_j+U_jT_i=I_R\otimes\Op{z_{ij}},\qquad
 z_{ij}=a_i\otimes b_j-b_i\otimes a_j .
\]
\end{lemma}
\begin{proof}
The reference blocks at a single site are
\[
 U=\begin{pmatrix}bb^*&-ba^*\\-ab^*&aa^*\end{pmatrix},\qquad
 T=\begin{pmatrix}aa^*&ba^*\\ab^*&bb^*\end{pmatrix}.
\]
The upper left block of the sum is
\[
 b_ib_i^*\otimes a_ja_j^*+a_ia_i^*\otimes b_jb_j^*
 -b_ia_i^*\otimes a_jb_j^*-a_ib_i^*\otimes b_ja_j^*.
\]
This equals $\Op{z_{ij}}$. The lower right block is identical. The upper right block of $U_iT_j$ is $b_ib_i^*\otimes b_ja_j^*-b_ia_i^*\otimes b_jb_j^*$ and changes sign on exchanging the sites. The lower left cancels in the same way.
\end{proof}

\secname{The sign of the excess.}
Write $\E A=\Tr(DA)$. Multiply $QD=0$ on the left by $M\sum_i U_i$ and take the trace. Using $U_iT_i=-U_iN_i$ gives
\begin{equation}\label{eq:balance}
 0=\sum_i \E{M U_i(M-N_i)}+
       \sum_{i<j}\E{M(U_iT_j+U_jT_i)} .
\end{equation}
Every term of the second sum is nonnegative by Lemma~\ref{lem:pair}, since $M$ acts on the reference alone. For the first sum use $D_i=r_iP_i+R_i$ with $R_i\succeq0$ and $R_ip_i=0$. Set $v_i=Mu_i$. Since $\langle p_i|v_i\rangle=k_i\tau$,
\begin{align}
 \E{M U_i(M-N_i)}
 &=\langle v_i-k_ip_i|D_i|v_i\rangle\notag\\
 &=r_i|k_i|^2\tau(\tau-1)+\bra{v_i}R_i\ket{v_i}.
 \label{eq:local}
\end{align}
If $\tau>1$, the right side of~\eqref{eq:local} is strictly positive at every site, contradicting~\eqref{eq:balance}. This proves Theorem~\ref{thm:main}. At $\tau=1$ each summand in~\eqref{eq:balance} vanishes individually. Appendix~\ref{sec:eq} uses these zero terms to recover the extremizers.

\section{Erasure and spin alignment}\label{sec:erase}
Let $K_2(H)$ denote the sum of the two largest eigenvalues of a Hermitian matrix. We now allow a finite spectator $E$ in all complements. Assume $\dim B_i\ge2$.

\begin{corollary}[Rank-two erasure]\label{cor:erase}
Let $\Pi$ be a rank-two orthogonal projection on $B_1\otimes\cdots\otimes B_n\otimes E$.
For $a_i\ge0$,
\begin{equation}\label{eq:erasure}
 \sum_i a_i\|\Tr_{B_i}\Pi\|_\infty\le\sum_i a_i+\max_i a_i .
\end{equation}
The bound is sharp.
\end{corollary}
\begin{proof}
For orthonormal vectors $f_0,f_1$ spanning the range, purify $\Pi/2$ by $(\ket0 f_0+\ket1 f_1)/\sqrt2$. Its reference is flat. The two marginals across the cut $RB_i$ versus the rest have the same nonzero spectrum. Hence $\|\Tr_{B_i}\Pi\|_\infty=2q_i$. Apply~\eqref{eq:main}, bounding the weights on the positive parts by their maximum. Two product words differing only at a site of largest weight span an extremizing range. Conversely, purifying any flat-reference state gives a complementary state of the form $\Pi/2$, and choosing indicator weights recovers~\eqref{eq:main}.
\end{proof}

In the dual problem of Alhejji and Knill~\cite[(V.1)--(V.4)]{ak}, this gives a classical optimizer even when the spectrum is merely majorized by $(1/2,1/2,0,\ldots)$. Indeed, the allowed spectra form the convex hull of permutations of this vector. Equivalently, every vertex of the probability simplex cut by the coordinate caps $1/2$ has exactly two nonzero entries, since two interior entries could be perturbed in opposite directions. Keep an eigenbasis fixed and use convexity of the weighted marginal norms.

\begin{corollary}[Single-site factors]\label{cor:fan}
For each $i$ let $S_i\succeq0$ on $B_i$ have two largest eigenvalues $\alpha_i\ge\beta_i$. The states $\omega_i$ on the complementary factors may be chosen independently. Then
\begin{equation}\label{eq:alignment}
 \max_{(\omega_i)} K_2\Big(\sum_i S_i\otimes\omega_i\Big)
       = \sum_i\alpha_i+\max_i\beta_i .
\end{equation}
\end{corollary}
\begin{proof}
First take $S_i=a_i I_i$. The rank-two variational principle gives
\[
 K_2\Big(\sum_i a_i I_i\otimes\omega_i\Big)
 =\max_{\Pi}\sum_i a_i\Tr((\Tr_{B_i}\Pi)\omega_i)
 \le\sum_i a_i+\max_i a_i
\]
by Corollary~\ref{cor:erase}. In general, for a unit top vector $u_i$,
$S_i\preceq\beta_i I+(\alpha_i-\beta_i)\Op{u_i}$. Apply the preceding bound to the identity terms and use the trace for each positive remainder. To attain equality use the complementary restrictions of one product of all $u_i$ and a pure spectator. Test on that product and the word changing only a site of largest $\beta_i$ to an orthogonal second eigenvector.
\end{proof}

For four qubits the equally weighted average of replacements by $I/2$ has $S_i=I/8$. Its sharp value is $5/8$. More generally the fixed factors in~\eqref{eq:alignment} can be disjoint blocks grouped into sites. Arbitrarily overlapping fixed blocks are outside this argument.

\begin{proposition}[A simultaneous matrix bound]
For arbitrary unit-ray projectors $P_i$ on $R B_i$ and $N_i=\Tr_{B_i}P_i$, some probability vector $a$ satisfies
\[
 \sum_i P_i\ \le\ \Big(\sum_i N_i+\sum_i a_i N_i\Big)\otimes I .
\]
\end{proposition}
\begin{proof}
Fix a state $\omega$ with invertible reference marginal $\sigma$. Put $w_i=\Tr(\sigma N_i)$. Set $\omega'=(2\sigma)^{-1/2}\omega(2\sigma)^{-1/2}$ and $P'_i=\sqrt{\sigma}P_i\sqrt{\sigma}/w_i$ on the reference factor. Then $\omega^\prime_R=I/2$, the rays have unit norm and
$2\Tr(\omega' P'_i)=\Tr(\omega P_i)/w_i$.
By~\eqref{eq:main},
\[
 \sum_i(\Tr(\omega P_i)-w_i)
 \le \max_i w_i\sum_i(2\Tr(\omega'P'_i)-1)_+\le\max_i w_i .
\]
Singular reference states follow by continuity. Thus for every $\omega$ the maximum over probability vectors $a$ of the expected right side minus the expected left side is nonnegative. Both domains are compact and convex and the difference is bilinear. The minimax theorem interchanges the minimum over $\omega$ with this maximum and gives a single $a$ for all states.
\end{proof}

\section{The spectral region at arbitrary reference bias}\label{sec:bias}
\begin{theorem}\label{thm:bias}
Fix a reference density operator with eigenvalues $p\ge q$, $p+q=1$.
Suppose $\dim B_i=d_i\ge2$. The vectors
$\ell_i=\lambda_{\max}(\rho_{RB_i})$ attainable when mixed states are allowed are exactly
\[
 \ell_i\ge p/d_i\quad(1\le i\le n),\qquad
 \sum_{i=1}^n(\ell_i-p)_+\le q.
\]
\end{theorem}
\begin{proof}
The lower bound follows by tracing out $B_i$ in $\rho_{RB_i}\preceq\ell_i I$.
For $q>0$, purify in a reference eigenbasis as
$\sqrt p\,|0\rangle u+\sqrt q\,|1\rangle v$, with $u,v$ orthonormal
on the receivers and a common spectator. The reference complement is
$C=q\Pi+(p-q)|u\rangle\langle u|$, with $\Pi$ the rank-two projector
onto their span. Complementary spectra identify
$\ell_i=\|\operatorname{Tr}_i C\|_\infty$. On any nonempty set $J$
of receivers the triangle inequality and the flat law applied to
$\Pi/2$ by purification give
\[
 \sum_{i\in J}\ell_i
 \le q(|J|+1)+(p-q)|J|=p|J|+q.
\]
Take $J=\{i:\ell_i>p\}$ if nonempty. For $q=0$ the reference factors
and the same conclusion holds.

Conversely allocate $s_i\ge(\ell_i-p)_+$ with $\sum_i s_i=q$.
The state
\[
 \sqrt p\,|0\rangle|0^n\rangle
   +|1\rangle\sum_i \sqrt{s_i}\,|e_i\rangle
\]
has pair eigenvalues $p+s_i$ and $q-s_i$, apart from zeros. Here $e_i$ has a single one at $i$.
Independently depolarizing receiver $i$ interpolates continuously from
this value to $p/d_i$ without changing any other pair, so all targets
are reached.
\end{proof}

\paragraph{Rigidity away from the flat reference.}
For $p>q>0$, equality $\sum_i\ell_i=np+q$ forces precisely the displayed
weighted states, up to local isometries and a spectator factor.
Indeed equality in the upper bound forces
$\|\operatorname{Tr}_i |u\rangle\langle u|\|_\infty=1$ for every $i$,
so $u=|0^n\rangle\eta$ after local basis choices. Equality in each
triangle inequality means the complementary word with receiver $i$
omitted, tensored with $\eta$, is a maximizing vector of
$\operatorname{Tr}_i C$. Since $v\perp u$, the part of $v$ with all other receivers in zero and the spectator in $\eta$ has its $i$th factor orthogonal to $|0\rangle$. Rotate that vector, if nonzero, to the local $|1\rangle$ direction. These choices are independent. This gives
$\ell_i=p+q|\langle e_i,\eta|v\rangle|^2$.
The squared overlaps sum to one, hence $v$ is supported on these
orthonormal words and phases can be absorbed locally. If $q=0$,
equality simply requires all receivers to be pure.

\secname{Why the reference bias matters.}
At $p=q=1/2$, the coefficient of $|u\rangle\langle u|$ in the decomposition of $C$ vanishes. This is precisely where the larger equality family from Appendix~\ref{sec:eq} can occur. For $p>q>0$, equality fixes the pure product branch and its coherent single-excitation partner.

\section{The negativity region for qubit receivers}\label{sec:neg}
Suppose now that \emph{every receiver is a qubit}. Use the convention $z_i=(\|\rho_{RB_i}^{T_{B_i}}\|_1-1)/2$. Let $\sigma=\rho_R=\operatorname{diag}(p,q)$ with $p\ge q>0$, $p+q=1$. A pure reference gives only zero negativities.

\begin{theorem}\label{thm:neg}
The attainable vectors of pair negativities, allowing mixed states, are exactly
\begin{equation}\label{eq:negregion}
 z_i\ge0,\qquad \sum_i f(z_i)\le1,\qquad
 f(z)=\frac{z(q+z)}{q(p+z)} .
\end{equation}
The sharp maximum of $\sum_i z_i$ is
\[
 \frac{\sqrt{(n-1)^2q^2+4npq}-(n-1)q}{2}
 \quad\text{at fixed bias},\qquad
 \frac{n}{n-1+2\sqrt n}\quad\text{over all biases}.
\]
\end{theorem}

\secname{Necessity.}
Fix one pair $B=\rho_{RB_i}$ and omit identity factors on the receiver. The qubit identity $JX^{\mathsf T}J^*=(\Tr X)I-X$ for $J=|0\rangle\langle1|-|1\rangle\langle0|$ makes its partial transpose unitarily equivalent to $\sigma-B$. Put $C=\sigma^{-1/2} B\sigma^{-1/2}$. Since $\Tr C=2$, the congruent matrix $I-C$ has at most one negative eigenvalue. Thus $z=(\lambda_{\max}(B-\sigma))_+$. We prove $f(z)\le(\lambda_{\max}(C)-1)_+$.

For $z>0$ choose a unit vector $v$ with $Bv=(\sigma+zI)v$, and let $x$ be its population at reference bit zero, $s=px+q(1-x)$. By Cauchy--Schwarz for $B$,
\[
 C\ge\frac{|u\rangle\langle u|}{s+z},\qquad
 u=\sigma^{-1/2}(\sigma+zI)v .
\]
The zero-bit diagonal of the partial trace, using $\Tr_{B_i}C=I$, gives $x(p+z)^2\le p(s+z)$ and hence $x\le p(q+z)/(pq+2pz+z^2)$. Now
\[
 \lambda_{\max}(C)\ge
 \frac{x(p+z)^2/p+(1-x)(q+z)^2/q}{x(p+z)+(1-x)(q+z)}
 \ge 1+f(z).
\]
The fraction is a weighted average of $1+z/p$ and $1+z/q$ with increasing weight on the smaller term. Substituting the upper bound on $x$ gives the final expression. Apply \eqref{eq:main} to the single global state whitened by $(2\sigma)^{-1/2}$, whose pair marginals are $C_i/2$. This proves necessity.

\secname{Attainment and optimization in Theorem~\ref{thm:neg}.}
Set $s_i=f(z_i)$ and $s_0=1-\sum_i s_i$. Add one spectator qubit and use the normalized vector
\[
 \sqrt p\,|0\rangle |0^n\rangle |0\rangle
  +\sqrt q\,|1\rangle\left(
     \sum_{i=1}^n\sqrt{s_i}|e_i\rangle|0\rangle
       +\sqrt{s_0}|0^n\rangle|1\rangle\right).
\]
In the $|01\rangle,|10\rangle$ basis, the only potentially negative block of the $i$th partial transpose is
\[
 \begin{pmatrix}0&\sqrt{pqs_i}\\ \sqrt{pqs_i}&q(1-s_i)\end{pmatrix}.
\]
The magnitude of the negative part is the nonnegative root of
$z^2+q(1-s_i)z-pqs_i=0$, exactly the prescribed $z_i$. This proves sufficiency, including $s_i=0$.

\par\smallskip The function $f$ is increasing and $f''(z)=2p(p-q)/(q(p+z)^3)\ge0$. By Jensen's inequality $nf(Z/n)\le\sum_i f(z_i)\le1$ for $Z=\sum_i z_i$. Equal shares $s_i=1/n$ attain the largest total. At $p=q$ all allocations on the upper face attain it. The equation $nf(Z/n)=1$ becomes
\[
 Z^2+(n-1)qZ=nq(1-q).
\]
Solving gives the fixed-bias formula. For $q>0$, divide by $q$ and use $Z^2/q+nq\ge2\sqrt n\, Z$. This proves the second formula, with equality for $q=\sqrt n/(n-1+2\sqrt n)$. \hfill$\square$

\secname{Four receivers.}
For a flat reference $f(z)=2z$, so the maximum sum is $1/2$. At arbitrary bias the maximum is $4/7$. The state
\[
 \sqrt{5/7}\,|0\rangle|0000\rangle
 +\sqrt{1/14}\,|1\rangle\sum_{i=1}^4|e_i\rangle
\]
gives $1/7$ at every receiver. The two maxima refer to different constraints on the reference. The formula for ordinary negativity here uses the two-dimensional partial-transpose identity on the receiver. The spectral sharing theorem itself permits receivers of arbitrary finite dimension.

\subsection{Pure realizations and the biased boundary}
\secname{Every point has a pure realization for $n\ge2$.}
The extra qubit in the preceding construction can be eliminated. Take $u_i\ge0$ for $0\le i\le n$ with $\sum_{i=0}^n u_i=1$, and form the unit vector
\[
 \sqrt p\,|0\rangle|0^n\rangle+
 \sqrt q\,|1\rangle\left(\sum_{i=1}^n\sqrt{u_i}|e_i\rangle+\sqrt{u_0}|1^n\rangle\right).
\]
Let $F_i(u)=f(z_i)$ for $1\le i\le n$ and $F_0(u)=1-\sum_{i=1}^n F_i(u)$, so $F$ maps the simplex continuously to itself. If $u_i=0$ for $i\ge1$, tracing out the other receivers kills all coherence between the two reference branches. The pair is separable, giving $F_i(u)=0$. If $u_0=0$, the construction in Section~\ref{sec:neg} gives $F(u)=u$.

For any desired simplex point $y$, apply Brouwer's fixed point theorem to
\[
 u\longmapsto
 \frac{\big((u_j+y_j-F_j(u))_+\big)_{j=0}^n}{\sum_{j=0}^n (u_j+y_j-F_j(u))_+}.
\]
The denominator is at least one. At a fixed point, $u_j=0$ implies $F_j(u)=0$ by the face conditions, hence $y_j=0$. No negative term was truncated, so the denominator is one and $F(u)=y$. This proves the claim. For $n=1$ a pure two-qubit state with this spectrum gives only $\sqrt{pq}$.

For $n\ge3$ there is also a direct choice. Set $a=\sum_i z_i^2/[q(p+z_i)]$, $b=\sum_i z_i/(p+z_i)$ and $V=a/(1-b)$. Since $a+b\le1$ and $a=0$ only at the origin, $b<1$ and $V\le1$. Take $u_i=z_i(z_i+qV)/[q(p+z_i)]$ for $i>0$ and $u_0=1-V$. The all-one word differs from each singleton after deleting any one site, so the negative block now gives $z_i[z_i+q(V-u_i)]=pqu_i$, as desired.

\secname{Rigidity on the biased boundary.}
Suppose $p>q>0$ and $\sum_i f(z_i)=1$. The reference and all receivers of positive negativity must form a pure weighted single-excitation state, tensored with an arbitrary state of the other receivers. At every site with $z_i>0$, the local inequalities of Section~\ref{sec:neg} must be equalities. The fraction there is strictly decreasing in $x$, forcing the stated upper endpoint for $x$. Thus $w=u/\sqrt{s+z}$ in that proof has the form $|0,a\rangle+\sqrt{s_i}|1,b\rangle$ for unit vectors $a,b$ and $s_i=f(z_i)$. The positive remainder $C-|w\rangle\langle w|$ has zero population at reference zero, hence lives on reference one. Tracing the receiver gives $a\perp b$. Moreover $\lambda_{\max}(C)=\|w\|^2$ forces that remainder to annihilate $w$. Thus it equals $(1-s_i)|1,a\rangle\langle1,a|$.

In a joint purification put all zero-negativity receivers in the spectator and use the bases $a,b$ at the others. Conditioned on reference zero the normalized branch must be $|0\cdots0\rangle\eta$ for a unit spectator vector $\eta$, since each local conditional output is pure. The pair coherence after undoing the filter is $\sqrt{pqs_i}$. Thus the normalized reference-one branch has overlap $\sqrt{s_i}$ with $|e_i\rangle\eta$. These orthogonal components exhaust its norm. This proves the boundary claim. In particular strict convexity forces equal weights at the maximum total for strict bias.

\secname{The special role of qubits.}
One cannot replace each qubit receiver in the flat negativity formula by a four-dimensional one. Mix the $4/7$ example above equally with its reference-bit flip, recording the branch in a separate classical bit at every receiver. The reference is flat. Each partial transpose is a direct sum of two equally weighted blocks with unchanged negativity, so the sum remains $4/7$. This poses no problem for Theorem~\ref{thm:main}, which concerns the largest eigenvalue.

\section{Related results and verification}

\secname{Which alignment problem?}
In the notation of Alhejji and Knill~\cite{ak}, the free subsets in our application are the complements of single sites. The order of the Ky Fan sum is two, independently of the number of summands. Alhejji~\cite{al} proved the two-letter case. Alhejji and Kelson-Packer~\cite{akp} and Guterman and Wolf~\cite{gw} treat two tensor products with many factors. Wolf and Zhou~\cite{wz} allow many products across one common bipartition. Our terms can use different bipartitions and an entangled state on each complement.

Song and Chen~\cite[Eq.~(11)]{sc} and Alhejji and Kelson-Packer~\cite[Example~4.1]{akp} give violations at the third eigenvalue sum. In the latter example even the complementary states are products. Song and Chen also proposed requiring all the free states to be marginals of one state. This is a genuine restriction. For instance, pure GHZ states $(|000\rangle+|111\rangle)/\sqrt2$ on $ABC$ and $ABD$ agree on $AB$, but purity on $ABC$ would force a product across $ABC|D$. Related work includes the three-qubit compatible result of Zhang and Wang~\cite{zw}, whose Theorem~C.4 retains singletons, and a four-qubit uniform-weight claim in a research note by Zhang~\cite{zhang}. Neither compatibility nor uniform weights are required in Corollary~\ref{cor:fan}. We make no inference about the full entropy conjecture.

\secname{Pair constraints.}
Swap identities occur in quantum Max Cut~\cite{swap}, and maximally entangled pair tests appear in quantum Hamiltonians~\cite{jorquera} and asymmetric cloning~\cite{cloning}. Eriksson~\cite[Theorem~1.1]{eriksson} gives a Schmidt-dependent star bound. Here the reference marginal is fixed but every top ray can have its own Schmidt spectrum and basis. The multiplier in~\eqref{eq:balance} depends on all these rays.

For pure three-qubit states the negativity region already appears in Allen and Meyer~\cite[Eq.~(12)]{am}. Substituting their coordinates $x=2z_1$, $y=2z_2$, $z=2\sqrt{pq}$ gives the left side of their inequality as
$8q(p+z_1)(p+z_2)(1-f(z_1)-f(z_2))$.
Theorem~\ref{thm:neg} addresses any number of qubit receivers, including mixed joint states. Lyu~\cite{lyu} considers squared negativity for pure tripartite states. Guo~\cite{guo} gives mixed-state obstructions for bounds in terms of the global-cut negativity. A mixed state's reference spectrum need not determine that negativity.

\secname{Formal scope.}
The Lean~4 companion proves both inequalities in Theorem~\ref{thm:main} for arbitrary finite receiver dimensions and the exact four-qubit-receiver maximum $5/2$. For qubit receivers it also proves the operator-norm erasure bounds with a spectator, the weighted erasure inequality, the biased spectral upper bound and the flat maximum $1/2$ for total ordinary negativity. The simplex construction, general equality classification, full attainable regions and biased optimum $4/7$ are analytic results in this paper. The formalization uses Lean~4.35.0 and Mathlib.

\secname{Disclosure.}
John Tripodo directed this project. OpenAI ChatGPT and Codex agents developed mathematical arguments, drafted and revised the text, implemented the formal proofs and performed automated reviews. These checks do not establish priority. No independent human mathematical verification or peer review is claimed.

\appendix
\section{Equality at a flat reference}\label{sec:eq}
Every state below may be purified with a finite spectator $E$. A receiver is active if $q_i>1/2$. We distinguish two equality problems.
\begin{theorem}[Equality states]\label{thm:eq}
Equality in the positive-part bound~\eqref{eq:main} holds exactly when the active subsystem, including $R$, belongs to one of the two families below, up to local changes of basis and isometric embeddings. Omitted systems may form part of the spectator. For equality in $2\sum_i q_i\le n+1$, every inactive receiver must in addition factor as a pure state.
\end{theorem}
Indeed the untruncated sum loses exactly $\sum_i(1-2q_i)_+$ relative to the clipped sum. For example, adjoining an independent maximally mixed qubit to a Bell pair gives $(q_1,q_2)=(1,1/4)$ and saturates only the clipped bound.

\subsection{The two families}
Write $1,\ldots,m$ for the active receivers, $m\ge1$. The following formulae specify purifications of their joint state with $R$.
\begin{enumerate}
\item \emph{Weighted adjacent Dicke states.}
Take $x_1,\ldots,x_m>0$, not all equal, and $1\le k\le m$ satisfying
$e_k(x)=e_{k-1}(x)$, where $e_j$ is the elementary symmetric polynomial,
$e_0=1$. Put $z_S=\prod_{i\in S}\sqrt{x_i}$ and let $|S\rangle$ be the
binary word with ones on $S$. Up to a spectator factor, the state is
\[
 |\psi\rangle=\frac{|0\rangle\sum_{|S|=k}z_S|S\rangle
             -|1\rangle\sum_{|S|=k-1}z_S|S\rangle}
            {\sqrt{2e_{k-1}(x)}} .
\]
In particular the active state is pure, and the reference marginals of
the active top rays commute.

\item \emph{A common reference marginal for all active top rays.}
Let $M$ be a qubit density matrix with both eigenvalues in
$[1/(m+1),m/(m+1)]$, and let $K=\sqrt M$. With symmetric powers taken
over $\mathbb C^2$, choose any unit vector $\chi$ with reference marginal
$M$ in
\[
 \left[(\mathbb C^2\otimes\operatorname{Sym}^m)
             \ominus\operatorname{Sym}^{m+1}\right]\otimes E .
\]
Then $|\psi\rangle=2^{-1/2}(K_R^{-1}\otimes I)\chi$.
\end{enumerate}

\subsection{Equality equations}
The compression in Section~\ref{sec:proof} restricts every active receiver to a qubit. At equality the maximizing equations hold on these sites. In the notation of that proof put $K_i=\sqrt{N_i}$, $\Delta_i=N_i-M$, and let $F_i$ interchange $R$ and $B_i$. Superscripts in parentheses indicate factors. Choose each receiver basis so that
\[
 p_i=K_i^{(R)}\epsilon,\qquad
 u_i=K_i^{(i)}\epsilon,\qquad
 T_i=K_i^{(i)}F_i K_i^{(i)},\qquad
 \epsilon=|01\rangle-|10\rangle .
\]
The first identity follows because the two purifications of $N_i$ differ by a receiver unitary. The second follows by taking the conjugate cofactor in these bases, and the third by using $\Op\epsilon=I-F_i$ and moving $K_i$ through the swap. In particular $a_i=K_i\ket0$, $b_i=K_i\ket1$ in Lemma~\ref{lem:pair}.

Let $|\psi\rangle$ purify the maximizing state and put $w=(I\otimes\bigotimes_i K_i)|\psi\rangle$, suppressing identities on $E$. We claim
\begin{align}
 w&\in\mathbb C^2\otimes\operatorname{Sym}^m(\mathbb C^2)\otimes E ,
 &\langle\epsilon|_{Ri}\Delta_i^{(R)}w&=0,\label{eq:contractions}\\
 \Big(M^{(R)}+\sum_i N_i^{(i)}F_i\Big)w&=0.&&\label{eq:filtered}
\end{align}
Indeed each two-site expectation in~\eqref{eq:balance} is zero. Since $M>0$ and $z_{ij}=(K_i\otimes K_j)\epsilon$, contraction of $w$ with $\bra\epsilon$ on any two receivers vanishes. This proves symmetry.
For a single site, $\tau=1$ implies $v_i-k_i p_i=-\Delta_i u_i$ is orthogonal to $p_i$. Equation~\eqref{eq:local} gives $R_i v_i=0$, hence $D_i\Delta_i u_i=0$. Contracting the purification with $\bra{u_i}\Delta_i$ gives zero, which becomes the second identity of~\eqref{eq:contractions} after the other filters are applied. By symmetry this holds at any receiver for every matrix in the real span of the $\Delta_i$. Finally $Q|\psi\rangle=0$ by Lemma~\ref{lem:stat}. Conjugate by the receiver filters to obtain~\eqref{eq:filtered}.
\paragraph{Why the span has dimension at most one.}
All $\Delta_i$ are traceless Hermitian. If their span had dimension at
least two, a common change of basis would put both Pauli $X,Y$ in
the span, since simultaneous qubit conjugations act by all rotations of the Pauli coordinates and preserve the singlet line. The two equations with $X,Y$ force the $00$ and $11$
coefficients on each reference--receiver pair to vanish. Thus
\[
 w=|0\rangle|1\rangle^{\otimes m}e
     +|1\rangle|0\rangle^{\otimes m}f
\]
for spectator vectors $e,f$. In the filtered equation above, the coefficients
of the two displayed words are $M_{00}e$ and $M_{11}f$, since $m\ge2$
and no swap term contributes. This contradicts $M>0$ and $w\ne0$.

\paragraph{A line of differences forces simultaneous diagonalization.}
Suppose the span has dimension one. Choose the common basis so
$\Delta_i=d_iZ$, $Z=\operatorname{diag}(1,-1)$. Now $U=Z^{(R)}w$ is
symmetric in all $m+1$ qubits by the antisymmetric contractions.
Use $F_i Z^{(R)}w=Z^{(R)}w$, hence $F_i w=Z^{(i)}U$. Substitution in the filtered equation gives
\[
 \left(\sum_{j=0}^m (MZ)^{(j)}
              +\Big(\sum_i d_i\Big)I\right)U=0 ,
\]
where site zero is the reference. The real eigenvalues of $MZ$ have
opposite signs, since $MZ$ is similar to $\sqrt M Z\sqrt M$.
Let $u,v$ be corresponding eigenvectors, with $v$ the negative one.
The displayed equation selects a unique count $k$ of $v$ factors.
Thus $U$ is a single symmetrized tensor of $m+1-k$ copies of $u$
and $k$ copies of $v$, times a spectator vector.

Since $(MZ)^*Z=Z(MZ)$ we have $\langle u|Z|v\rangle=0$.
Also $N_iZ=MZ+d_i I$, so $N_i^{-1}v$ is proportional to $Zv$.
Therefore $K_i^{-1}u,K_i^{-1}v$ are orthogonal at each receiver.
Undoing the filters, the reference state is a mixture on $Zu,Zv$,
since the corresponding receiver tensors have different counts.
Flatness forces $1\le k\le m$ and $Zu\perp Zv$. Thus $MZ$ has an
orthogonal eigenbasis and real spectrum, hence is Hermitian.
It follows that $M$ commutes with $Z$. Writing
$N_i=\operatorname{diag}(a_i,1-a_i)$ and $x_i=a_i/(1-a_i)$ now gives
the first formula, since each $1$ on leaf $i$ introduces the relative factor $\sqrt{x_i}$ upon undoing $K_i$. Here $e_k=e_{k-1}$ expresses flatness.

Conversely the test $\sqrt{a_i}|01\rangle-\sqrt{1-a_i}|10\rangle$
has expectation
\[
 \frac{(1+x_i)e_{k-1}(x_{\ne i})}{2e_{k-1}(x)} .
\]
Summing the terms without and with $x_i$ counts the omitted and included indices, respectively. The two numerator sums are $(m-k+1)e_{k-1}$ and $k e_k$. Their sum gives the total $(m+1)/2$, so every test is optimal by Theorem~\ref{thm:main}. Each expectation
is strictly above $1/2$. For $k=1$ this is immediate, and otherwise
$e_{k-1}(x_{\ne i})>e_{k-2}(x_{\ne i})$. Indeed, if this last
inequality failed, strict log-concavity (Newton's inequalities) of the elementary symmetric
sequence on the remaining variables would imply
$e_k(x_{\ne i})<e_{k-1}(x_{\ne i})$, contradicting flatness after
reinserting $x_i$. Here $e_m(x_{\ne i})=0$.

\paragraph{Coincident marginals.}
When all $N_i=M$, symmetry of $w$ gives symmetry of the receiver
part of $|\psi\rangle$. The filtered equation is
$(I+\sum_i F_i)M^{(R)}w=0$. On the receiver-symmetric subspace
$I+\sum_i F_i=(m+1)\Pi_{\mathrm{sym}}^{m+1}$ by permutation averaging.
Since $M^{(R)}w=K^{\otimes(m+1)}K^{(R)}|\psi\rangle$, the vector
$\chi=\sqrt2 K^{(R)}|\psi\rangle$ has exactly the asserted support. Flatness
makes it normalized with reference marginal $M$. Conversely these
steps reverse. In particular the zero slack equation gives the
selected sum $(m+1)/2$ directly, using $P_i=M^{(R)}-T_i$.
Symmetry makes every receiver active.

For completeness, writing $D_j^m$ for the normalized uniform superposition of words
of weight $j$ on $m$ qubits, the indicated spin subspace has basis
\[
 \sqrt{\frac{k}{m+1}}\,|0\rangle|D_k^m\rangle
 -\sqrt{\frac{m+1-k}{m+1}}\,|1\rangle|D_{k-1}^m\rangle,\qquad
 1\le k\le m .
\]
In an eigenbasis of $M$, the reference population is a convex
combination of $k/(m+1)$. The interval is attained by combining
the two endpoint vectors with orthogonal spectator tags (for $m=1$
there is just one vector).

\paragraph{Inactive receivers and the rest of the system.}
In the weighted case the spectator factors from the active state. In the common case, the reference is still separable from the entire spectator. Indeed resolve the symmetric receiver identity as
\[
 \Pi_{\mathrm{sym}}^m=(m+1)\int (|u\rangle\langle u|)^{\otimes m}\,du
\]
with uniform probability on qubit rays. This follows by integrating in the Dicke basis, where the phases kill the off-diagonals and every diagonal is $1/(m+1)$. Use $u=(1,z)$, absorbing normalization in the positive measure. The contraction of $\chi$ against $\langle u|^{\otimes m}$ is $(-\bar z,1)\otimes f(\bar z)$ since the further contraction with $\langle u|$ on the reference vanishes. Here $f$ is a spectator-valued polynomial. Undoing the reference filter therefore gives a positive integral of product operators on the reference and spectator.

For an inactive receiver $j$ this representation gives $\rho_{Rj}$ as a positive integral of
\[
 |r(z)\rangle\langle r(z)|\otimes\sum_\ell |f_\ell(\bar z)\rangle\langle f_\ell(\bar z)|,
 \qquad r(z)=(2M)^{-1/2}(-\bar z,1)^{\mathsf T},
\]
where the $f_\ell$ are obtained by expanding $f$ in a basis of all spectator factors other than $j$. A top vector $p$ at $q_j=1/2$ lies in the kernel of $\rho_R\otimes I_j-\rho_{Rj}$. Its expectation against this difference integrates the sum of squares
$\sum_\ell\|g(z)\wedge f_\ell(\bar z)\|^2$, where $g(z)=(\langle r(z)|\otimes I_j)p$. Each square vanishes everywhere by continuity and full support. The nonzero polynomial $g$ is holomorphic, and each $f_\ell$ is antiholomorphic. Linear independence of the monomials $z^a\bar z^b$ forces every coefficient of every $f_\ell$ to be collinear with a fixed nonzero coefficient of $g$. Thus $j$ is pure. In the weighted case this already follows from $\rho_{Rj}=I/2\otimes \rho_j$. Conversely appending pure receivers contributes $1/2$ each, as required.


\begin{thebibliography}{99}\raggedright
\small
\bibitem{ak} M.~A. Alhejji and E.~Knill. Towards a resolution of the spin alignment problem. \emph{Commun. Math. Phys.} 405, 119 (2024). \arx{2307.06894}.
\bibitem{al} M.~A. Alhejji. Refining Ky Fan's majorization relation with linear programming. \emph{Ann. Henri Poincar\'e}, online 2025. \arx{2410.18254}.
\bibitem{akp} M.~A. Alhejji and C.~Kelson-Packer. A majorization relation for a sum of two tensor products of positive semidefinite operators. \arx{2607.07913} (2026).
\bibitem{am} G.~W. Allen and D.~A. Meyer. Polynomial monogamy relations for entanglement negativity. \emph{Phys. Rev. Lett.} 118, 080402 (2017). \arx{1502.04807}.
\bibitem{swap} A.~Bene Watts, A.~Chowdhury, A.~Epperly, J.~W. Helton and I.~Klep. Relaxations and exact solutions to quantum Max Cut via the algebraic structure of swap operators. \emph{Quantum} 8, 1352 (2024). \arx{2307.15661}.
\bibitem{eriksson} L.~Eriksson. Surpassing the $1/2$ barrier for general positive-term 2-local quantum Hamiltonians with arbitrary 1-local fields. \href{https://airr.science/papers/ARR-2026-208THEF7BK9J1B7M/versions/v2/}{AIRR working paper ARR-2026-208THEF7BK9J1B7M, v2} (2026).
\bibitem{guo} Y.~Guo. Negativity is not monogamous on mixed states. \arx{2612.10176} (2026).
\bibitem{gw} A.~E. Guterman and M.~M. Wolf. Poset-refined majorization relations. \arx{2607.28061} (2026).
\bibitem{jorquera} Z.~Jorquera, A.~Kolla, S.~Kordonowy, J.~S. Sadhu and S.~Wayland. Monogamy of entanglement bounds and improved approximation algorithms for qudit Hamiltonians. \arx{2410.15544}, v4 (2026).
\bibitem{cloning} A.~Kay, R.~Ramanathan and D.~Kaszlikowski. Optimal asymmetric quantum cloning. \emph{Quantum Inf. Comput.} 13, 880 (2013). \arx{1208.5574}.
\bibitem{lyu} L.~Lyu. Quantum negativity is monogamous. \arx{2611.40361}, v2 (2026).
\bibitem{sc} Z.~Song and L.~Chen. A counterexample to the strong spin alignment conjecture. \emph{J. Math. Phys.} 67, 112202 (2026). \arx{2603.25410}.
\bibitem{wz} M.~M. Wolf and Y.~Zhou. Ky Fan majorization for binary tensor products. \arx{2607.27116} (2026).
\bibitem{zhang} Y.~Zhang. \href{https://yuxuanzhang1995.github.io/assets/pdf/agentic/songchen-n4.pdf}{Song--Chen Conjecture 2 at $n=4$: a proof for uniform weights}. Research note, June 2026.
\bibitem{zw} D.~Zhang and Q.~Wang. Compatibility restores spin alignment for three qubits. \href{https://doi.org/10.5281/zenodo.22168801}{Zenodo, doi:10.5281/zenodo.22168801} (2026).
\end{thebibliography}
\end{document}